\documentclass[10pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs,microtype,url}
\newtheorem{theorem}{Theorem}
\newcommand{\proof}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\qed}{\unskip\nobreak\hfill\(\square\)\par}
\newcommand{\ttsort}{\textsf{ttsort}}
\newcommand{\djb}{\textsf{djbsort}}
\newcommand{\code}[1]{\texttt{#1}}
\title{ttsort: Constant-Time SIMD Sorting with Vertical Periodic Merging}
\author{Anton Totomanov}
\date{}
\begin{document}
\begin{center}
{\LARGE\bfseries ttsort: Constant-Time SIMD Sorting\\[4pt] with Vertical Periodic Merging\par}
\medskip
{\large Anton Totomanov}
\end{center}

\begin{abstract}
Constant-time SIMD sorting requires a public comparison schedule and an efficient mapping of its operands to lanes. We present ttsort, a numeric library whose vertical periodic merges operate on independent columns until a final cross-lane join. We prove that merging four runs requires exactly eight forward period-four templates to clean up the recursively merged residues. For the resulting sequence, every legal integer retiming carries at least three vectors between iterations. We classify both minimizers up to translation and identify the unique one with binary delays. We verify both results in Lean 4 and independently reproduce them by exhaustive search. Translation validation compares selected compiled routines with formally specified plans. Across six processors we evaluate lengths from 16 to 65,536. At matched AVX2 width, ttsort has lower median time than djbsort in 72 of 88 comparisons. On random 32-bit keys, vqsort overtakes ttsort on the Xeon at 16,384 keys and retains the lead at 65,536.
\end{abstract}

\section{Introduction}

Constant-time sorting in cryptographic software and enclave analytics must keep both control flow and memory addresses independent of the keys. NTRU Prime uses sorting to sample small polynomials~\cite{ntru}, and Classic McEliece sorts random labels paired with indices to generate a secret ordering of field elements~\cite{mce}. In an enclave, even a branchless partition can disclose the number of records satisfying a private predicate through the address of its next store. A sorting network fixes the access pattern, but its SIMD cost depends on how often the implementation must permute lanes to bring comparison partners together.

The eBACS project uses SUPERCOP to benchmark cryptographic primitives across machines~\cite{supercop}. Its \code{crypto\_sort} interfaces isolate integer sorting from the surrounding protocol, covering signed 16-, 32- and 64-bit keys and unsigned 32- and 64-bit keys. Bernstein's \djb{}~\cite{djb} provides both a constant-time SIMD baseline and a precedent for checking compiled sorting code. Its implementations exploit independent work in different lanes, and its verifier recovers a comparison circuit from machine code and checks a decomposition into two-way merges.

We study the cost of merging \emph{within} each lane. Vertical Periodic Merge sort (VPM-Sort) in \ttsort{}~\cite{tt} interprets successive vectors as rows of a transposed layout. Each lane holds a column to sort independently. A four-way merge recursively combines equal residue classes within a column, leaving a bounded discrepancy between them. The discrepancy admits a short, repeating cleanup, but a separate sweep for each comparison pattern would repeatedly load and store intermediate vectors. We therefore optimize the cleanup and its execution order separately.

The library has a zero-dependency C99 core with \code{no\_std} Rust and Zig bindings across eight backends. Its constant-time primitives include sorting, index and key-value sorting, top-$k$ in all three forms, rank selection, median and stable compaction of marked records. Lean~4 proofs cover the algorithms. For selected compiled routines we use angr and Z3 to check functional behavior and examine whether secret inputs influence branches or addresses.

\paragraph{Contributions.}
We reduce the four-way cleanup to 35 reachable profiles and prove a tight bound of eight forward period-four templates (Sections~\ref{sec:layout} and~\ref{sec:merge}). For this sequence we show that exactly two retimings up to translation minimize the carry at three vectors (Section~\ref{sec:time}). Both results have pure-core Lean proofs and independent executable checks. We connect the schedule to the compiled loop, distinguish the guarantees of each verification layer (Section~\ref{sec:verify}), and compare complete routines with cryptographic and general-purpose sorts on six processors (Section~\ref{sec:eval}).

\section{Vertical Periodic Merging and SIMD Layout}\label{sec:layout}

A horizontal network packs consecutive wires of one list into a vector. When partners occupy different lanes, a stage typically needs a permutation before min/max and a blend or equivalent selection afterwards. The permutation changes with the comparison distance. VPM-Sort instead assigns wire $i$ to the entire vector $R_i$, with $R_i[j]=x_{Wi+j}$ for width $W$. A comparator between rows now acts on $W$ independent lists. For signed 32-bit keys on AVX2 it costs one \code{vpminsd} and one \code{vpmaxsd}, with no shuffle (Figure~\ref{fig:lanes}).

\begin{figure}[htbp]
\centering
\begin{tabular}{@{}lcccc@{\qquad}lcccc@{}}
\toprule
\multicolumn{5}{@{}l}{One list across a register}&
\multicolumn{5}{l}{One list down each lane}\\
\cmidrule(r){1-5}\cmidrule(l){6-10}
Lane &0&1&2&3&Lane&0&1&2&3\\
\midrule
Input &7&2&6&1&Row 0&7&3&9&4\\
Swap neighbors &2&7&1&6&Row 1&2&8&5&0\\
Minimum &2&2&1&1&Row 2&6&1&8&3\\
Maximum &7&7&6&6&Row 3&1&5&2&6\\
\midrule
Choose lanes &2&7&1&6&Min of rows 0,1&2&3&5&0\\
&&&&&Max of rows 0,1&7&8&9&4\\
\bottomrule
\end{tabular}
\medskip

\small
\fbox{Sort short columns}\quad$\longrightarrow$\quad
\fbox{Merge four runs per lane}\quad$\longrightarrow$\quad
\fbox{Join sorted columns}
\caption{Adjacent comparisons in horizontal and vertical layouts. At left each min/max result is duplicated before lane selection. At right the same list occupies lane zero, and each min/max result contributes all four lanes.}
\label{fig:lanes}
\end{figure}

Consecutive loads already give this layout because the initial permutation of keys is immaterial to sorting. The fixed-width core sorts blocks of eight or sixteen rows with small networks, then grows sorted columns by merging four consecutive runs at a time. Only the final join of a block brings columns together, combining transposition, reverse pairings and bitonic merges~\cite{batcher}. This join can require multiple passes. The saving comes from keeping all preceding column comparisons lane-local.

\subsection{The four-way merge invariant}

Consider one lane and four sorted runs of equal length divisible by four. Generalizing Batcher's odd-even merge~\cite{batcher}, recursively merge the four subsequences at positions congruent to $t$ modulo four in their respective runs, for each $t=0,1,2,3$. Interleave the four outputs in residue order. These residues index positions \emph{within} a hardware lane. They are independent of $W$.

By the zero-one principle~\cite{knuth}, it suffices to track the zero prefix of each sorted run at an arbitrary threshold. Write its length as $z_j=4q_j+r_j$ with $0\le r_j<4$. Run $j$ contributes $q_j$ zeros to every residue and one more to the first $r_j$ residues. The zero-prefix height $h_t$ after recursive merging therefore satisfies
\[
 h_t=\sum_{j=0}^3 (q_j+[t<r_j]),\qquad
 h_0\ge h_1\ge h_2\ge h_3,\qquad
 h_0-h_3=\sum_{j=0}^3 [r_j>0]\le4 .
\]
For example, zero counts $(1,3,1,2)$ give heights $(4,2,1,0)$, whereas the sorted sequence of seven zeros followed by ones has heights $(2,2,2,1)$. The discrepancy spans at most four rows of four positions for any run length. Its location depends on the threshold and can differ across lanes, so the implementation must apply a uniform cleanup throughout the block.

\section{Template Optimality for Period-Four Cleanup}\label{sec:merge}

A \emph{forward period-four template} $(u,d)$ with $0\le u<4$ and $d>0$ compares $(4k+u,4k+u+d)$ for all integers $k\ge0$ with both endpoints present, placing the minimum first. A cleanup is a fixed sequence of such templates.

Leading all-zero rows and trailing all-one rows are invariant under every forward comparator. Removing the first $h_3$ rows and truncating or extending the remainder to four rows with ones therefore preserves the effect of every template up to translation. The normalized input domain is
\[
 \mathcal P=\{(a,b,c,0):4\ge a\ge b\ge c\ge0\},\qquad |\mathcal P|=\binom{7}{3}=35 .
\]
Exact reachability matters for a lower bound. For any such profile take four length-four runs with zero counts $0,1,2,3$ occurring respectively $4-a,a-b,b-c,c$ times. The invariant gives precisely the chosen heights. Thus even a cleanup specialized to these short runs must sort all 35 profiles with one sequence.

\begin{theorem}\label{thm:eight}
The shortest forward period-four cleanup for the interleaved results of four sorted runs has length eight. One minimum sequence, in execution order, is
\[
 (2,6),\ (3,6),\ (1,3),\ (3,3),\ (2,2),\ (3,2),\ (1,1),\ (3,1).
\]
\end{theorem}

\proof
The zero-prefix representation persists under cleanup even when the heights cease to be monotone. For $(u,d)$ let $v=(u+d)\bmod4$ and $q=\lfloor(u+d)/4\rfloor$. A comparison exchanges a one in residue $u$ with a zero in residue $v$ exactly for rows
\[
                         h_u\le k<h_v-q .
\]
For $u\ne v$ these disjoint exchanges extend one prefix and shorten the other by $\max(0,h_v-q-h_u)$. For $u=v$ every comparison is idle. Of the 54 pairs with $u+d<16$, twelve have $u=v$. Larger offsets cannot connect two positions in the window, leaving 42 actions.

We search for a shortest common sequence by breadth-first traversal. A state records the sixteen-bit output for \emph{each} input profile, indexed by that profile. Its target for input $p$ has $\sum_t p_t$ leading zeros followed by ones. Applying a template transforms all 35 outputs simultaneously. Identical states have identical continuations, so retaining only the first visit preserves a shortest path.

The independent checker \code{anc/optimality.py} packs a state into sixteen fields of 35 bits, one per wire. Set bits denote zeros, so the earlier output of a comparator is the union of the two bit sets and the later output their intersection. States are compared as exact integers. The numbers of newly reached states are
\[
\begin{array}{c|rrrrrrr}
\text{steps}&0&1&2&3&4&5&6\\ \hline
\text{new states}&1&18&195&1\,684&12\,108&71\,279&331\,243 .
\end{array}
\]
The initial state differs from the target. No outgoing edge from any displayed frontier, including depth six, reaches it. This excludes every sequence of length at most seven. The displayed witness reaches the target in eight steps. Restoring the constant rows and invoking the zero-one principle proves sufficiency.\qed

The bound counts spatial templates. It leaves open different periods, reversed comparator directions and networks with explicit permutations. Even for a fixed minimum sequence, template count alone determines neither memory traffic nor register demand.

\section{Retiming Optimality and Register Pressure}\label{sec:time}

Executing the eight templates as successive sweeps repeatedly materializes intermediate vectors. Instead, advance all eight sweeps together by four wires per iteration, delaying individual sweeps to respect dependencies. A wire is now a whole vector, so each value needed again in a later iteration occupies a vector register if the loop avoids spills.

Index the templates of Theorem~\ref{thm:eight} by $i=0,\ldots,7$. A retiming assigns an integer lag $\ell_i$ to each template, executing instance $k$ at step $s=k+\ell_i$ and breaking ties in template order. It is legal if it preserves that order on every shared wire. We consider the steady state, extending $k$ over the integers and omitting out-of-range pairs at block boundaries. Let $C$ count the vectors live across an interior iteration boundary assuming one load and one final store per wire, with no recomputation. This excludes temporaries local to a single iteration.

An endpoint at position $4k+x$ has offset $x-4\ell_i$ from the moving origin $4s$. The following table groups uses of a wire by residue, in template order. The first and last offsets determine the lifetime, while the intermediate offsets constrain legality.
\[
\begin{array}{c|c|cccc}
\text{residue}&\text{template indices}&\multicolumn{4}{c}{\text{offsets in execution order}}\\ \hline
0&0,2,4,7&8-4\ell_0&4-4\ell_2&4-4\ell_4&4-4\ell_7\\
1&1,2,5,6&9-4\ell_1&1-4\ell_2&5-4\ell_5&1-4\ell_6\\
2&0,3,4,6&2-4\ell_0&6-4\ell_3&2-4\ell_4&2-4\ell_6\\
3&1,3,5,7&3-4\ell_1&3-4\ell_3&3-4\ell_5&3-4\ell_7
\end{array}
\]

\begin{theorem}\label{thm:carry}
For the sequence of Theorem~\ref{thm:eight}, every legal integer retiming satisfies
\[
 C=3+2(\ell_6-\ell_0)+2(\ell_7-\ell_1)\ \ge\ 3 .
\]
Up to a common shift, exactly two schedules attain equality. They are
$(0,1,e,1,0,1,0,1)$ for $e\in\{-1,0\}$.
\end{theorem}

\proof
For a fixed wire $w$, a use at offset $a$ occurs at step $(w-a)/4$. Thus legality is equivalent to nonincreasing offsets along each row of the table, with equal offsets handled by the tie rule. If the extreme offsets differ by $4b$, each wire in that residue survives $b$ boundaries. One new wire of that residue enters at each step, so exactly $b$ such wires are live across any interior boundary.

Summing the four first offsets minus the four last offsets and dividing by four yields the stated expression. The last two rows force both lag differences in it to be nonnegative. At equality the two rows have zero span, so all four offsets in each row coincide. Set $\ell_0=0$. Row 2 then reads
\[
                  2=6-4\ell_3=2-4\ell_4=2-4\ell_6 .
\]
Hence $\ell_3=1$ and $\ell_4=\ell_6=0$. Row 3 forces $\ell_1=\ell_5=\ell_7=1$ as well. The complete lists for rows 0 and 1 are now
\[
               (8,4-4\ell_2,4,0),\qquad (5,1-4\ell_2,1,1).
\]
They are both nonincreasing exactly when $-1\le\ell_2\le0$. Both choices are legal and give the claimed cost.\qed

An independent enumeration avoids an arbitrary bound on the lags. The three nonnegative step gaps between consecutive uses in each row telescope to its lifetime, so the twelve gaps sum to $C$. There are $\binom{15}{3}=455$ assignments of total cost at most three. Each gap fixes a lag difference, and the graph of these constraints connects all eight templates. Setting $\ell_0=0$ therefore determines every lag or exposes a contradiction. The checker recovers exactly the two stated schedules.

\paragraph{Register schedule.}
Only $e=0$ permits all lags to lie in $\{0,1\}$. The loop \code{vf4\_4\_reg} uses this schedule. Each column below gives two independent comparisons in offsets from $4s$, with columns executed left to right.
\[
\begin{array}{cccc}
 \text{first}&\text{second}&\text{third}&\text{fourth}\\ \hline
 (2,8)&(1,4)&(2,4)&(1,2)\\
 (-1,5)&(-1,2)&(-1,1)&(-1,0)
\end{array}
\]
The iteration enters with offsets $0,1,4$ in registers and loads $-1,2,5,8$. After the comparisons it stores $-1,0,1,2$. Advancing the origin by four renames the surviving $4,5,8$ as $0,1,4$. Thus the next iteration starts in exactly the same configuration. A short opening step fills the pipeline and two closing steps omit pairs that would extend past the end.

Each iteration performs eight vector comparisons with four loads and four stores. Separate sweeps that materialize both outputs of every comparator would require sixteen loads and sixteen stores for the same work. The fused loop has seven logical data vectors, three carried and four new. The lower bound concerns the carried part for this sequence. Physical register allocation also depends on instruction selection, temporary values and unrolling, which motivates a separate spill audit.

\section{Library Architecture and Layered Verification}\label{sec:verify}

\paragraph{Interface and threat model.}
Length, type, buffer locations, direction, requested ranks and counts, and processor capabilities are public. Keys, payloads and selection marks are secret. We require identical control flow and addresses under changes to those secrets, assuming data-independent instruction timing. The caller must protect outputs such as a private compaction count or a permutation subsequently used for indexing. The contract excludes physical leakage and speculative execution.

Public feature dispatch selects AVX-512, AVX2, SSE4.2, NEON, SVE, RVV~1.0, WebAssembly SIMD128 or portable C99. The library supports signed and unsigned 16-, 32-, 64- and 128-bit keys and IEEE binary32 and binary64. Flipping the sign bit maps unsigned order to signed order. For floating point, complementing the lower bits of negative encodings implements \code{totalOrder} with signed integer comparisons while preserving NaN payloads on inversion. A 128-bit comparison resolves equal high words by unsigned low words and applies the resulting mask to both halves.

\paragraph{Irregular lengths and partial results.}
A public decomposition into regular blocks with local sentinel padding avoids rounding the entire input up to a power of two. At $n=761$, the AVX2 signed 32-bit plan sorts 512 keys downwards and 249 upwards, padding the latter to 256 before a truncated bitonic join. AVX-512 splits the remainder into 128 and 121, padding the latter to 128. Both plans use seven extra slots instead of 263.

Streaming top-$k$ retains the best $k$ elements after each block merge. Selection refines a rank by two or four bits per full scan using masked counts or bit slices, avoiding secret bucket addresses. Median selects the lower middle rank for even lengths. Compaction uses ORCompact~\cite{orc} to route marked records stably through fixed pairs. In the allocation-free build the archived audit found no heap allocator symbols and bounded individual stack frames by 6\,KiB. Nested frames accumulate, and insufficient caller scratch can force quadratic in-place index sorting.

\subsection{Algorithmic proofs}

The pure-core Lean~4 development~\cite{lean,tt} covers periodic merging, transposition, arbitrary-length sorting and specialized order transformations, as well as top-$k$, selection and compaction. In \code{VpmSort.Period4Opt}, theorem \code{VpmSort.period4\_cleanup\_optimal} combines validity of the eight-template witness with a lower bound for all well-formed forward templates. The proof uses a different representation from the breadth-first search in Section~\ref{sec:merge}.

A node of the refutation DAG records a set of unsorted profiles and a remaining template budget. At budget one, every active template leaves a counterexample. At an internal node, for each of the 42 possible first moves, the resulting set contains a previously refuted subset with enough budget to exclude every suffix. Whole-row shift normalization and zero-one duality (reverse and complement) allow reuse of these subsets. The root draws its profiles from $\mathcal P$ and excludes budget seven. Lean's kernel checks the 689-node certificate in \code{VpmSort.Period4OptCert} via \code{decide +kernel}.

For Theorem~\ref{thm:carry}, \code{VpmSort.carryCount\_ge\_three} and \code{VpmSort.carryCount\_eq\_three\_iff} establish the bound and characterize equality for legal integer lags. For delays restricted to zero and one, \code{VpmSort.f4\_4\_d4\_lags\_unique\_binary\_optimum} shows that only the implemented schedule attains three. The axiom audit at commit \code{5b7b66b} with Lean 4.35.0 covers 1,150 declarations across ten roots. The only permitted axioms are propositional extensionality, classical choice and quotient soundness. The development contains no \code{sorry}, \code{native\_decide} or custom axioms.

\subsection{Translation validation and trace checks}

For a well-formed plan with an appropriate upper sentinel, \code{Plan.compile\_sorts\_int} establishes sortedness and preservation of counts below every threshold. The plan emitter produces a scalar comparison circuit. Independently, angr~\cite{angr} symbolically executes the compiled ELF routine at a fixed public length. The validator rewrites the resulting expressions into scalar minima and maxima using rules checked with Z3~\cite{z3}. The archived rule test covers 114 rules.

The structural check identifies inputs by position and internal nodes by operation and unordered operand identities, then compares the ordered vector of output identities. For structurally different min/max circuits, a Boolean miter asks whether any output can differ on shared inputs. Unsatisfiability implies equivalence by the zero-one principle. Direct bit-vector specifications cover selected routines with payloads or marks.

The archive contains 27 plans and 240 object checks across AVX2, AVX-512, SSE4.2, NEON and portable C. Of these, 61 match ordered expressions, 30 use Boolean miters and 32 check direct specifications. The remaining eight graph extractions and 109 trace checks establish no output equivalence. All 240 report zero symbolic branch forks and zero symbolic addresses. For the two 761-key plans, all outputs match, despite different graph sizes of 35,926 and 37,326 scalar nodes for AVX2 and AVX-512, respectively. These checks rely on plan emission, instruction lifting and models, the Python validator and Z3. They apply only to the objects, lengths and paths examined.

\paragraph{Compiled code and leakage tests.}
The instruction audit restricts branches and opcodes, including masked memory operations. A separate performance audit checks vector stack accesses, including folded memory operands. All sixteen combinations of GCC~13.3 or Clang~18.1, AVX2 or AVX-512, and \code{-O3}, \code{-O2}, \code{-Os} or \code{-O} passed the instruction audit. At \code{-O3} and \code{-O2} all passed the performance audit, including the zero-spill check for \code{vf4\_4\_reg}. Six whole-object performance audits failed at the other levels. Their exit codes do not identify the responsible loop.

The AVX2 Valgrind taint run detected no secret-dependent branches or addresses. Across thirteen dudect experiments~\cite{dudect}, the largest absolute Welch statistic was 1.39 against a threshold of 4.5. These observations cannot exclude leakage outside the sampled executions. Guard pages exercised 668 AVX2 configurations and 26 injected allocation failures tested fallback behavior.

\section{Cross-Architecture Evaluation}\label{sec:eval}

We evaluate complete sorts at lengths $16,32,64,128,256,512,761,1024,4096,16384,65536$. We use SUPERCOP for cryptographic sorts and sort-research-rs~\cite{srr} for general-purpose algorithms. Comparisons are within host and harness.

\paragraph{Experimental design.}
The AMD EPYC 9V74 and the Intel Xeon (identified only as 2.20\,GHz) support AVX-512. The Intel Core i3-12100 and AMD EPYC 7B12 support AVX2. Arm results cover a Neoverse N2 and a virtualized Apple M1. Linux runs were pinned to a core and the M1 run was unpinned. The 9V74 used GCC~15.2, the other Linux hosts GCC~13.3 and the M1 Apple Clang~17.

The SUPERCOP 20261018 harness loads shared objects via \code{dlopen} and checks results against a reference sort. Both harnesses run competitors in one process, rotating their order over five rounds with warmup. Each call receives a fresh copy of the same input outside the timed interval. Medians cover 75 calls through 1,024 keys, 35 at 4,096 and 16,384, and 25 at 65,536. Quartiles measure variation across repetitions of one input. Fenced \code{RDTSCP} readings give x86 reference cycles per key. On Arm we report ns per key using monotonic time on Linux and raw uptime on macOS in C, and \code{Instant} in Rust.

\begin{table}[!htbp]
\centering
\caption{Median time per signed key (\ttsort{} / SUPERCOP), in reference cycles on x86 and ns on Arm. The x86 reference for 32 and 64 bits is \djb{} 2026avx2. Arm uses aarch64 for 32 bits and portable4 for 64 bits. All 16-bit references are portable4.}
\label{tab:signed}
\medskip
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\multicolumn{7}{@{}l}{\textit{int32}} \\
$n$ & 9V74 & Xeon & i3 & 7B12 & N2 & M1 \\
\midrule
16 & 3.25/3.25 & 10.88/11.50 & 5.75/6.12 & 4.19/4.25 & 2.00/6.00 & 2.56/5.25 \\
64 & 1.62/1.62 & 1.91/2.16 & 2.44/2.50 & 1.75/1.75 & 1.25/7.88 & 0.66/6.52 \\
256 & 1.32/1.83 & 7.72/2.70 & 2.67/2.79 & 1.85/1.93 & 2.12/12.03 & 1.14/9.44 \\
761 & 2.36/3.04 & 3.16/4.92 & 3.86/4.41 & 3.05/3.37 & 3.03/16.76 & 1.70/13.36 \\
1024 & 2.26/2.72 & 3.26/4.36 & 3.37/4.13 & 2.55/2.97 & 2.80/17.62 & 1.38/14.16 \\
4096 & 2.92/3.89 & 4.25/6.27 & 4.44/5.93 & 3.64/4.27 & 3.80/24.38 & 1.84/19.84 \\
16384 & 4.19/5.34 & 6.03/8.67 & 5.82/7.54 & 4.62/5.89 & 5.33/32.55 & 2.72/26.78 \\
65536 & 5.87/6.88 & 8.28/11.65 & 8.41/10.24 & 6.61/7.88 & 7.08/42.70 & 3.81/35.93 \\
\addlinespace
\multicolumn{7}{@{}l}{\textit{int64}} \\
$n$ & 9V74 & Xeon & i3 & 7B12 & N2 & M1 \\
\midrule
16 & 4.88/4.88 & 12.00/7.88 & 8.25/10.50 & 5.62/5.62 & 3.00/7.00 & 2.62/7.81 \\
64 & 2.84/3.66 & 3.59/6.66 & 5.62/7.69 & 3.52/3.52 & 4.00/10.38 & 2.59/7.81 \\
256 & 4.06/5.69 & 5.09/12.39 & 7.21/13.35 & 5.01/6.15 & 6.00/18.66 & 3.25/12.70 \\
761 & 6.08/8.58 & 8.01/19.38 & 11.50/19.60 & 8.34/9.58 & 9.02/27.46 & 4.98/19.27 \\
1024 & 5.21/8.63 & 6.71/19.73 & 10.19/20.55 & 7.12/9.47 & 9.12/29.40 & 4.60/20.47 \\
4096 & 7.36/12.05 & 9.11/28.03 & 13.60/27.77 & 9.94/13.31 & 13.01/42.35 & 6.44/30.64 \\
16384 & 9.84/16.06 & 12.39/38.09 & 19.63/37.51 & 14.91/18.14 & 17.81/58.84 & 8.67/46.21 \\
65536 & 12.79/20.61 & 16.67/49.51 & 26.34/48.55 & 20.34/23.57 & 24.23/80.21 & 12.05/65.32 \\
\addlinespace
\multicolumn{7}{@{}l}{\textit{int16}} \\
$n$ & 9V74 & Xeon & i3 & 7B12 & N2 & M1 \\
\midrule
1024 & 2.49/83.08 & 3.06/109.01 & 4.63/84.38 & 3.23/86.73 & 3.41/25.24 & 2.60/22.18 \\
65536 & 4.95/235.79 & 6.67/342.02 & 7.80/227.01 & 7.03/248.90 & 6.78/69.89 & 4.80/70.69 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Cryptographic sorts}

Table~\ref{tab:signed} reports selected lengths using AVX-512 on the 9V74 and Xeon, AVX2 on the i3 and 7B12, and NEON on both Arm hosts. The 16-bit panel and Arm 64-bit panel compare with portable code, so their large gaps conflate algorithm and backend. The N2 archive also includes SVE results for \ttsort{} but no separate SUPERCOP NEON comparator.

For signed 32-bit keys on the AVX2 hosts the medians nearly coincide at 64 elements and separate at 4,096. On the Xeon, \ttsort{} takes nearly three times the reference time at 256 keys yet leads at 1,024. The 64-bit series on that host also starts with a loss at 16 keys and shows a substantial advantage at larger sizes.

\newpage
At matched AVX2 width, \ttsort{} has 72 lower medians, nine ties and seven higher medians against \djb{} across eleven sizes, two signed types (32 and 64 bits) and four x86 hosts. With AVX-512 enabled where available for \ttsort{}, the counts become 76, nine and three. We weight sizes equally and count ties at archived precision. Neither comparison isolates the cleanup.

A separate Node.js run on the i3 at 4,096 signed 32-bit keys measured 3.6184\,ns per key with WebAssembly SIMD128 and 43.3806\,ns with the scalar build. The timing comparison gives no assurance that JIT compilation preserves constant-time behavior.

\begin{table}[!htbp]
\centering
\caption{Random signed 32-bit inputs in the sort-research-rs harness. Entries are median reference cycles per key on x86 and ns per key on Arm. The x86-simd column denotes Intel's x86-simd-sort. A dash means no measurement.}
\label{tab:random}
\medskip
\setlength{\tabcolsep}{9pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & \ttsort{} & vqsort & x86-simd & ipnsort & driftsort & radsort \\
\midrule
\multicolumn{7}{@{}l}{\textit{Xeon}} \\
64 & 2.3438 & 5.5000 & 4.0000 & 27.2812 & 35.8125 & 60.5625 \\
256 & 2.3750 & 2.9062 & 6.5469 & 35.6172 & 44.4375 & 35.2422 \\
761 & 3.9317 & 6.0920 & 8.2733 & 42.3968 & 47.7135 & 26.4205 \\
1024 & 4.2305 & 6.9961 & 8.3496 & 43.6367 & 49.2871 & 25.5234 \\
4096 & 5.2847 & 8.1187 & 10.8652 & 56.9927 & 69.4966 & 24.0796 \\
16384 & 9.1881 & 9.0305 & 16.2701 & 65.3754 & 83.7352 & 23.9556 \\
65536 & 11.1031 & 7.5826 & 16.6493 & 40.8274 & 54.9866 & 16.3047 \\
\addlinespace
\multicolumn{7}{@{}l}{\textit{9V74}} \\
16384 & 5.3098 & 47.1742 & 58.0303 & 21.4376 & 25.7191 & 10.4419 \\
65536 & 8.2214 & 60.8824 & 72.3922 & 28.6696 & 40.2739 & 10.5558 \\
\addlinespace
\multicolumn{7}{@{}l}{\textit{i3}} \\
16384 & 6.0911 & 8.9979 & -- & 27.6047 & 36.5117 & 13.1503 \\
65536 & 8.1043 & 9.4954 & -- & 33.1153 & 42.3435 & 13.7297 \\
\addlinespace
\multicolumn{7}{@{}l}{\textit{7B12}} \\
16384 & 6.0356 & 9.3741 & -- & 24.7523 & 35.2881 & 14.8865 \\
65536 & 6.6237 & 10.2843 & -- & 30.5946 & 42.0255 & 15.1529 \\
\addlinespace
\multicolumn{7}{@{}l}{\textit{N2}} \\
16384 & 5.3424 & 8.5019 & -- & 9.7587 & 12.4915 & 5.1686 \\
65536 & 7.1060 & 9.5357 & -- & 11.3051 & 13.4500 & 5.1294 \\
\addlinespace
\multicolumn{7}{@{}l}{\textit{M1}} \\
16384 & 2.6627 & 8.6288 & -- & 8.7331 & 12.6292 & 3.1917 \\
65536 & 3.6596 & 10.6004 & -- & 10.1840 & 14.2231 & 3.1573 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{General-purpose sorts on public inputs}

On random 32-bit keys, the Xeon series in Table~\ref{tab:random} favors \ttsort{} over vqsort~\cite{vq} and x86-simd-sort~\cite{intel} through 4,096 keys. At 16,384, vqsort has a small lead. The middle half of the timings spans 8.99 to 9.36 cycles per key for \ttsort{} and 8.90 to 9.69 for vqsort. The intervals overlap. At 65,536 keys the corresponding intervals are 10.93 to 11.42 and 7.49 to 7.83. The medians bracket the crossover without locating it exactly.

The other five machines still favor \ttsort{} over vqsort at 65,536 keys. Radix sorting leads by 16,384 on the N2 and by 65,536 on the M1. On both hosts with x86-simd-sort measurements, \ttsort{} leads x86-simd-sort at every sampled size. The unusually high competitor times on the 9V74 warrant replication. Even the Xeon timing for \ttsort{} at 256 keys differs markedly between harnesses, so we avoid comparisons across tables.

On descending inputs of length 16,384 on the 9V74, ipnsort and driftsort each take under one reference cycle per key against about 5.6 for \ttsort{}. Exploiting an ordered run would disclose a property of the input.

\section{Related Work and Limitations}\label{sec:limits}

Batcher's mergers~\cite{batcher} provide the recursive decomposition. Dowd et al.~\cite{dowd} repeat a fixed sequence of layers in time. Here periodicity refers to spatial translation along the wires. The lower bound applies to the residual merge problem and gives no bound on general sixteen-input sorting networks. The carry bound further fixes the template sequence and the class of retimings.

Bernstein's \djb{}~\cite{djb} recovers two-way mergers from compiled code. Our validator obtains a hierarchy including four-way merges from an explicit plan before inspecting the object. This requires maintaining plans alongside implementations and a separate equivalence check when optimizations alter the graph. The approach complements verified cryptographic libraries such as HACL* and EverCrypt~\cite{hacl,ever} by targeting specific compiled instances. The resulting evidence does not extend automatically to other lengths, flags, linked programs or instruction timings.

SIMD quicksort implementations~\cite{bramas,vq,intel} can combine fixed small networks with data-dependent partition trees. Their performance on public inputs illustrates the cost of forgoing such choices. Even on random keys, the $O(\log^2 n)$ work per key of VPM-Sort leaves room for partitioning and radix algorithms to gain ground as $n$ grows. The measurements cover in-memory numeric arrays with fixed orders. They omit RVV, and a controlled substitution of the cleanup alone would be needed to attribute speed differences to that step.

\newpage
\paragraph{Reproducibility.}
Revision \code{d37bf26c1b97} of \ttsort{}~\cite{tt} supplies the archived measurements and binary-validation records. The measurements predate the validation build and lack source identifiers for the Xeon and 7B12. The archived 986-declaration audit also predates the optimality proofs in \code{VpmSort.Period4Opt} at \code{5b7b66b}. In the bundle, \code{python3 -O anc/optimality.py} independently checks both optima and \code{python3 -O anc/extract\_tables.py} checks all 310 table medians against the records. Rebuilding Lean proofs and rerunning binary validation require the source repository and toolchain.

\end{document}